\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Dissipation compatible with correlations and responses: exact realization, resource bounds, and finite-model certificates},pdfauthor={Mark Gladden},pdfsubject={C108 / CXS61-05b}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\KL}{D_{KL}}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\Chat}{\widehat C_s}
\newcommand{\Rhat}{\widehat R_s}
\newcommand{\Ws}{\mathcal W_s^B}
\title{Dissipation compatible with correlations and responses:\\exact realization, resource bounds, and finite-model certificates}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
What stationary dissipation is forced by complete two-point correlations and conjugate linear responses? For finite irreducible bidirectional continuous-time Markov chains with even variables and a specified symmetric energy perturbation, we show that these data alone have entropy-production infimum zero. Every such chain's data pair admits exact alternative realizations with a fixed finite state count, bounded unperturbed escape rates, and a positive symmetric $L^2$ relaxation gap, while readout amplitudes diverge. A common amplitude envelope restores an inverse-square lower scale whenever the measured response defect is nonzero. For planar rotational data, we determine the exact infimum under a disk envelope and a visible-jump activity cap, including feasibility and finite attainment. A seven-state example shows how a radial measurement can enforce attainment without changing the vector correlations or responses. We then give conditions for representing the selected data on a prescribed observed alphabet. Exact forward closure preserves the physical data under stationary-flux compression; a filtered residual energy certifies approximate correlations at all lags and responses averaged over finite bins. The resulting finite model has no larger entropy production than the hidden chain. These population guarantees separate the information needed for thermodynamic inference from the information needed to certify a reduced model.
\end{abstract}
\vspace{0.6em}
]
\section{Introduction}\label{sec:intro}
Suppose an experiment determines every two-point correlation of selected observables and their complete linear response to a conjugate field. What is the least stationary dissipation compatible with these data? This is an inverse question about a class of realizations. Its answer depends on which readout amplitudes, activities, alphabets, and additional statistics are retained alongside the measured functions.

That distinction matters because dissipation can be determined from fluctuation--response violation in a more calibrated setting. The Harada--Sasa equality concerns velocity correlations and force responses for specified Langevin dynamics with a friction/noise calibration~\cite{harada2005}. Here the readouts may be arbitrary functions of hidden finite states, and the intervention is a fixed symmetric energy tilt of those functions. Changing the realization while preserving these selected data does not preserve a Langevin coordinate, its mobility, or its velocity response. The two questions impose different physical information.

We establish three linked results. First, every correlation/response pair generated by a finite irreducible bidirectional chain admits alternative finite realizations with exactly the same functions at every lag and entropy production tending to zero. A positive realization preserves the stationary covariance metric; compensated rare occupation then reduces dissipation while amplifying the readout. One fixed target-dependent state count, bounded unperturbed escape rates, and a positive symmetric relaxation gap suffice. The changing amplitude and one-time law are essential.

Second, retaining resources changes the variational problem. A common readout envelope gives an inverse-square lower scale when the measured response defect is nonzero. For a planar rotational target we obtain the exact infimum under a disk envelope and a visible-jump activity cap, together with strict feasibility and finite-attainment conditions. The seven-state example in Section~\ref{sec:resources} makes the distinction concrete: vector data and a one-time law remain fixed while a radial measurement selects an attained conditional minimum.

Third, we ask whether one actual finite model on a prescribed observed alphabet can represent the selected data. A measured closure identity makes stationary-flux compression exact for their correlations and physical responses. When derivative-based closure is unstable, a filtered residual energy instead certifies all-lag correlations and finite-bin responses. An endpoint-pair construction supplies a genuine finite generator with no larger entropy production; its fit is assessed using a separate energy for each model. This last result certifies a model, and does not solve an entropy-minimization problem for noisy data.

The constructions build on established mechanisms. Finite-state covariance realization has a substantial history~\cite{brockett1998}; positive cubature and moment-preserving Markov intertwinings are classical tools~\cite{bayer2006,filipovic2020}. Reset spectral shifts~\cite{rose2018} and rare-occupancy counterexamples to spectral entropy bounds~\cite{shiraishi2026} motivate the dilution step. The added requirement here is exact simultaneous preservation of arbitrary finite-chain correlations and the physically conjugate response, including their amplitudes, with the stated dynamical controls.

For the resource bounds, cross-correlation geometry and cycle equality conditions already play a central role in the affinity bounds of Ohga, Ito, and Kolchinsky~\cite{ohga2023}, the amplitude-sensitive entropy bound of Shiraishi~\cite{shiraishi2023}, and the activity-sensitive bounds of Gu~\cite{gu2024}. The entropy--traffic convexity is also established~\cite{vo2022}. Our variational claims require, in addition, matching realizations of the complete physical data and a finite-attainment analysis. Bounds using further product-observable information~\cite{raux2026} or local edge responses~\cite{kwon2026} retain information that the unrestricted realization theorem permits to change.

Finally, state merging, stationary-flux optimization, and temporal entropy contraction are due to prior work, notably Skinner and Dunkel~\cite{skinner2021}. Residual forecast certification~\cite{colbrook2023}, quantitative coarse-graining~\cite{hilder2023}, and stationary-weighted resolvent reduction~\cite{stephan2025} address related approximation questions. Here the specific bridge is from measured correlations and the conjugate physical response~\cite{baiesi2009} to closure or a two-sided filtered residual energy. Table~\ref{tab:contracts} summarizes the information classes. Sections~\ref{sec:realization}--\ref{sec:resources} concern exact thermodynamic infima; Sections~\ref{sec:finite}--\ref{sec:filtered} concern exact or certified finite representations. Proofs are collected in Appendices~\ref{app:positive}--\ref{app:grid-reversible}.

\section{Model, intervention, and information}\label{sec:model}
Let $L$ be the row, or backward, generator of a finite irreducible continuous-time Markov chain. Its off-diagonal entries are $k_{ij}\ge0$, $L\one=0$, and its stationary row law is $\pi>0$. Unless explicitly discussing an extended entropy bound, the support is bidirectional: $k_{ij}>0$ if and only if $k_{ji}>0$. All state variables and readouts are even under time reversal. Set $k_B T=1$, and write
\begin{equation}\label{eq:adjoint}
 W=\diag\pi,\qquad L^\dagger=W^{-1}L^\top W,\qquad
 S=\frac{L+L^\dagger}{2}.
\end{equation}
The semigroups generated by $L$ and $L^\dagger$ contract stationary $L^2(\pi)$. The form $-S$ is strictly positive on centered functions.
We use $\|\cdot\|_2$ for the Euclidean operator norm of a coordinate matrix; norms of maps into state functions use the stationary $L^2(\pi)$ inner product. The symmetric relaxation gap is the smallest eigenvalue of $-S$ on the centered subspace. This gap need not equal the slowest spectral decay rate $\min_{\lambda\ne0}(-\operatorname{Re}\lambda)$ of $L$.

An $n\times d$ matrix $F$ has rows $f_i^\top$ and centered observable columns: $\pi F=0$. For a map from observable coordinates to state functions, $F^*=F^\top W$; ordinary coordinate-space adjoints are transposes. Thus $\Sigma=F^*F$ is the covariance. We use a positive definite $\Sigma$ whenever its inverse is written, discarding redundant channels if necessary. In the normalized results, $\Sigma=I$.

The intervention is fixed by the same readout, not fitted as an independent input channel:
\begin{equation}\label{eq:tilt}
 k_{ij}(h)=k_{ij}\exp\!\left[\frac{h\cdot(f_j-f_i)}2\right].
\end{equation}
The diagonal is the negative outgoing sum. The system starts in its unperturbed stationary law. For a time-dependent small field, our response convention is
\[
 \delta\EE[f_a(X_t)]=\sum_b\int_0^tR_{ab}(t-u)h_b(u)\,du+o(\|h\|).
\]
Linearizing the forward equation at this law gives the source $-Sf_b$ for channel $b$, in agreement with Ref.~\cite{baiesi2009}. With $P_t=e^{tL}$,
\begin{equation}\label{eq:CR}
 C(t)=(P_tF)^*F,\qquad R(t)=(P_tF)^*(-SF).
\end{equation}
Here $C_{ab}(t)=\EE[f_a(X_t)f_b(X_0)]$: the first index is the future measured channel, and the second response index is the perturbed channel. We use C/R as shorthand for this selected pair of matrix functions. The step susceptibility is $\chi(t)=\int_0^tR(u)\,du$. All response statements concern the derivative at zero field; equality of these derivatives does not imply equality of finite-field responses.

For unordered edges define stationary current and traffic
\begin{equation}\label{eq:JT}
 J_{ij}=\pi_i k_{ij}-\pi_jk_{ji},\qquad
 T_{ij}=\pi_i k_{ij}+\pi_jk_{ji}.
\end{equation}
The entropy production and visible activity are
\begin{align}
 \sigma(L,\pi)&=\sum_{i<j}J_{ij}\log\frac{\pi_i k_{ij}}{\pi_jk_{ji}},\label{eq:entropy}\\
 a_f(L)&=\sum_{i,j:\,f_i\ne f_j}\pi_i k_{ij}.\label{eq:activity}
\end{align}
Zero/zero edge terms are omitted. Invisible transitions between equal readouts contribute no visible activity but may contribute entropy. A visible-activity cap is not a cap on total hidden activity. Counts from a discretely sampled record can miss jumps and cannot, by themselves, supply the upper cap used below.
The rate $\sigma$ is the stationary path entropy-production rate in units of $k_B$ per unit time. Its interpretation as thermodynamic entropy production uses local detailed balance for the modeled transitions~\cite{shiraishi2023}. The mathematical comparisons below concern the finite generators and the intervention~\eqref{eq:tilt}.

Forward closure alone has the consequence
\begin{equation}\label{eq:closure-CR}
\begin{aligned}
 LF=FB^\top\quad\Longrightarrow\quad C(t)&=e^{tB}\Sigma,\\
 R(t)&=e^{tB}D,\quad
 D=-\frac{B\Sigma+\Sigma B^\top}{2}.
\end{aligned}
\end{equation}
Indeed $(P_tF)^*=e^{tB}F^*$ and $F^*(-S)F=D$. Adjoint closure $L^\dagger F=FB$ is a stronger property of some constructions, not a necessary hypothesis for this implication. Neither closure of these selected channels nor equality of their C/R implies that the observed path process is Markov.

\begin{table*}[t]
\caption{Different information classes lead to different conclusions. All claims use the physical perturbation~\eqref{eq:tilt}. Rates and state counts may vary unless a row says otherwise. The entropy comparison is always between actual finite generators, not an arbitrary matrix fit.}\label{tab:contracts}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.17\textwidth}p{0.35\textwidth}X@{}}\toprule
Question & Information held fixed & Conclusion and scope\\\midrule
Unrestricted realization & A finite-chain C/R pair at every lag & Entropy infimum zero; a single finite state count, bounded escapes, and positive stationary gap suffice. Alphabet, one-time law, and amplitude may change.\\[3pt]
Rotational resource problem & $C=e^{tB}$, $R=\alpha e^{tB}$, $|f_i|^2\le M^2$, $a_f\le A$ & Exact feasibility, infimum, and attainment classification. The disk and ideal visible activity are essential.\\[3pt]
Radially conditioned problem & The same data, $|f|^2\in\{0,M^2\}$, and positive radial traffic $H=-2K'_z(0)/M^4$ & A different exact infimum; a rational-angle finite optimizer can now exist for $M^2>2$.\\[3pt]
Exact alphabet reduction & A fixed finite alphabet, selected exponential C/R, and compatible static data & A stationary-flux quotient preserves selected physical data and visible activity while not increasing entropy. It need not reproduce observed paths.\\[3pt]
Filtered finite-model certificate & Normalized C/R filters, a calibrated $D_0=R(0)$ or valid upper bound, and exact population endpoint pairs & An observed-alphabet generator with no larger entropy. Separate energies for the hidden and constructed models certify all-lag C and finite-bin R errors; this is a fit certificate, not an optimizer.\\\bottomrule
\end{tabularx}
\end{table*}

\Needspace{10\baselineskip}
\section{Exact data with arbitrarily small dissipation}\label{sec:realization}
\begin{theorem}[Unrestricted exact realization]\label{thm:zero}
Fix finitely many centered real observables of a finite irreducible bidirectional chain, and fix their complete pair $C_0(t),R_0(t)$ under~\eqref{eq:tilt}. Over alternative finite irreducible bidirectional realizations of that pair,
\begin{equation}\label{eq:zero-inf}
 \inf\sigma=0.
\end{equation}
There is a realizing family with one fixed finite state count, uniformly bounded unperturbed escape rates, and a uniformly positive stationary-$L^2$ symmetric relaxation gap. The observation alphabet, stationary one-time law, and readout amplitudes are not fixed.
\end{theorem}
The state count and rate/gap constants depend on the target. The theorem is not a uniformly efficient realization result. Its proof has two constructive steps: first replace the target by a complete positive realization preserving its stationary metric; then dilute that realization while compensating its drift. Appendix~\ref{app:positive} supplies the details.

\subsection{A positive realization with the correct metric}
\begin{lemma}[Positive realization in the stationary metric]\label{lem:lift}
For every real matrix $B$ with $-\sym B>0$, there are a finite complete generator $Q$, a stationary law $w>0$, and $Z$ such that
\begin{equation}\label{eq:lift}
 wZ=0,\quad Z^*Z=I,\quad QZ=ZB^\top,\quad Q^\dagger Z=ZB.
\end{equation}
Moreover $Q_{ij}\ge q\eta w_j$ for $i\ne j$, the escape rates are at most $q$, and the symmetric gap is at least $q\eta$, for fixed $q,\eta>0$.
\end{lemma}

To construct this lift, make $T=I+B/q$ a strict Euclidean contraction. Write a rescaled $T$ as a convex combination of orthogonal maps. Their positive polynomial kernels on a sphere reproduce the required first moments in both directions. Exact positive cubature converts that kernel into a finite stochastic matrix while preserving the first and second moments. Positive cubature is classical~\cite{bayer2006}; generator/moment intertwinings also appear in Markov cubature~\cite{filipovic2020}. The stationary metric and strict complete-graph margin are the properties needed here.

For an arbitrary target chain, choose an orthonormal basis $Z_0$ of its entire centered $L^2$ space and set $B=(Z_0^*L_0Z_0)^\top$. Connectedness makes $-\sym B$ positive definite. Write $F_0=Z_0H^\top$. Then
\begin{equation}\label{eq:target-representation}
 C_0=He^{tB}H^\top,\qquad R_0=-He^{tB}\sym(B)H^\top.
\end{equation}
The lift~\eqref{eq:lift}, observed through $F=ZH^\top$, is an exact complete-chain replacement. No normality or diagonalizability is required. This is a linear isometry of the relevant space, not an algebra-preserving map: indicator functions need not remain indicators.

\subsection{Compensation and rare occupation}
Let $\Pi_w=\one w$ and choose $r=q\eta/2$. The compensated active generator
\begin{equation}\label{eq:compensate}
 \overline Q=Q-r(\Pi_w-I)
\end{equation}
has strictly positive off-diagonal rates. Add a hub $*$ with active-to-hub rate $r$ and hub-to-$i$ rate $\varepsilon r w_i/(1-\varepsilon)$, for $0<\varepsilon\le1/2$. Its stationary law and readout are
\begin{equation}\label{eq:hub-law}
 \pi^\varepsilon=(\varepsilon w,1-\varepsilon),\qquad
 F_\varepsilon=(F/\sqrt\varepsilon,0).
\end{equation}
On active centered functions, the hub exit cancels the reset subtraction in~\eqref{eq:compensate}, for both the generator and its stationary adjoint. Consequently
\begin{equation}\label{eq:hub-result}
 C_\varepsilon=C_0,\quad R_\varepsilon=R_0,\quad
 \sigma_\varepsilon=\varepsilon\sigma(\overline Q,w).
\end{equation}
The hub edges are balanced. Escapes are at most $q$, and the symmetric gap is at least $r$. Thus the vanishing cost does not require large unperturbed rates or a closing stationary gap.

The active sector becomes rarer while its amplitude grows: a second moment contains one factor $\varepsilon$ from occupation and two factors $\varepsilon^{-1/2}$ from the readout, so it stays fixed. The cost is in the readout: amplitudes grow as $\varepsilon^{-1/2}$ and nonzero fourth moments as $\varepsilon^{-1}$. The stationary-$L^2$ gap does not fix the frequency of visits to this increasingly rare sector. The numerical C/R functions remain fixed while both the readout map and its stationary law change; this is more than a change of units for a fixed experiment. The infinitesimal response is preserved, but no common nonzero finite-field window is controlled by the construction. Full path laws and higher moments are not preserved. These distinctions separate the theorem from bounds using additional amplitude, stationary-weight, or product-observable information~\cite{shiraishi2023,gu2026,raux2026}, and from realization questions that fix the complete observed path law~\cite{aznagulov2026}.

\subsection{The readout cost of a nonzero response defect}
Define $\Delta_{ab}(t)=R_{ab}(t)+C'_{ab}(t)$ and the half-range $\rho_a=(\max_i f_a(i)-\min_i f_a(i))/2$.
\begin{proposition}[Envelope bound]\label{prop:envelope}
For all measured channels $a,b$,
\begin{equation}\label{eq:envelope}
 |\Delta_{ab}(t)|^2\le\rho_a^2R_{bb}(0)\,\sigma.
\end{equation}
If $\rho_a>0$ and $R_{bb}(0)>0$, division gives the entropy lower bound $\sigma\ge |\Delta_{ab}(t)|^2/[\rho_a^2R_{bb}(0)]$.
If a fixed finite-realizable pair has some nonzero $\Delta_{ab}(t)$, its compatible entropy infimum under $|f_a(i)|\le M$ for every measured component satisfies
\begin{equation}\label{eq:inverse-square}
 \sigma_{\min}(C,R;M)=\Theta(M^{-2})\qquad(M\longrightarrow\infty).
\end{equation}
The constants are target-dependent; no optimal prefactor is asserted.
\end{proposition}
The lower bound is a stationary-current Cauchy--Schwarz argument, given in Appendix~\ref{app:positive}. The upper bound takes $\varepsilon$ proportional to $M^{-2}$ in~\eqref{eq:hub-law}. If $\rho_a=0$ or $R_{bb}(0)=0$, the corresponding channel is constant and the defect vanishes; the undivided inequality remains well defined. A positive constant in~\eqref{eq:inverse-square} is not claimed when every measured defect is zero.

\section{An exact resource frontier for rotational data}\label{sec:resources}
Consider the normalized two-channel target
\begin{equation}\label{eq:rotation}
 B=\begin{pmatrix}-\alpha&-\omega\\ \omega&-\alpha\end{pmatrix},\qquad
 C(t)=e^{tB},\quad R(t)=\alpha e^{tB},
\end{equation}
where $\alpha>0$ and $\omega\ne0$. Impose a centered Euclidean disk $|f_i|^2\le M^2$ and a finite cap $a_f\le A$ on actual visible-jump activity. Let $V(M,A)$ be the entropy infimum over all finite irreducible bidirectional hidden realizations of the complete pair~\eqref{eq:rotation}. Hidden duplicate readouts are allowed.
Here $\alpha$ is the correlation decay rate and $\omega$ its rotation frequency. Since $C(0)=I_2$, the mean squared radius is two; $M^2\ge2$ is therefore necessary before any dynamical constraint is considered.

\begin{theorem}[Exact disk/activity frontier]\label{thm:frontier}
The admissible class is nonempty precisely when
\begin{equation}\label{eq:feasibility}
 M^2\ge2,\qquad A>\frac{\alpha^2+\omega^2}{\alpha M^2}.
\end{equation}
On this domain,
\begin{equation}\label{eq:frontier}
 V(M,A)=2Aq_A\atanh q_A,\qquad
 q_A=\frac{|\omega|}{\sqrt{\alpha(AM^2-\alpha)}}.
\end{equation}
For $M^2>2$ no finite irreducible realization attains the infimum. For $M^2=2$, it is attained if and only if
\begin{equation}\label{eq:rational-angle}
 \frac{\theta_*}{2\pi}\in\mathbb Q,\qquad
 \theta_* =\arccos\!\left(1-\frac{2\alpha}{AM^2}\right).
\end{equation}
Without an activity cap, the infimum is $2\omega^2/(\alpha M^2)$ for $M^2\ge2$, and no finite realization attains it.
\end{theorem}
The value, existence, and attainment statements are separate. The strict activity threshold excludes a bidirectional finite-rate realization on its boundary. Above it the displayed value is an infimum; a finite optimizer must also satisfy the equality geometry and, at $M^2=2$, the rational-angle condition. A small numerical gap to the formula does not decide attainment.
The amplitude-only lower inequality is already contained in Shiraishi's fluctuation-oscillation bound~\cite{shiraishi2023}. Here it is accompanied by matching realizations of the entire specified physical C/R pair. The finite-activity formula also requires matching constructions and equality analysis; a lower estimate alone would not establish this variational statement.

\subsection{Geometry and matching generators}
For an unordered visible edge, put $d_{ij}=|f_j-f_i|$ and $s_{ij}=x_i y_j-y_i x_j$. The measured slopes fix
\begin{equation}\label{eq:slope-invariants}
 e=-\tr C'(0)=2\alpha,\quad h=C'_{yx}(0)-C'_{xy}(0)=2\omega,
\end{equation}
with $\sum Td^2=2e$ and $\sum Js=h$. The disk gives the exact nonnegative slack
\begin{equation}\label{eq:geometric-slack}
\begin{split}
 M^2d^2-\tfrac14d^4-s^2
 ={}&\left(M^2-\frac{|f_i|^2+|f_j|^2}{2}\right)d^2\\
 &+\frac{(|f_j|^2-|f_i|^2)^2}{4}.
\end{split}
\end{equation}
Writing $a=\sum_{\rm visible}T$, it follows that
\begin{equation}\label{eq:area-bound}
 \sum Ts^2\le2eM^2-e^2/a,\qquad
 h^2\le\Bigl(\sum J^2/T\Bigr)\Bigl(\sum Ts^2\Bigr).
\end{equation}
The convex function $\phi(u)=2\sqrt u\atanh\sqrt u$ then converts current/traffic into entropy. This is the same entropy--activity structure used in thermodynamic--kinetic uncertainty relations~\cite{vo2022}; the resulting bound decreases with $a$, so the upper cap $A$ can be substituted. Appendix~\ref{app:resources} gives the strict feasibility and equality arguments.

For the upper construction, set $\varepsilon=2/M^2$. Place $N$ readouts on the outer circle,
\begin{equation}\label{eq:polygon}
 f_j=M\bigl(\cos(2\pi j/N),\sin(2\pi j/N)\bigr).
\end{equation}
Choose a coprime step $p,N$ with $\theta=2\pi p/N\in(0,\pi)$, and use rates $j\to j\pm p$
\begin{equation}\label{eq:polygon-rates}
 k_\pm=\frac12\left[\frac{\alpha-r}{1-\cos\theta}
                  \pm\frac{\omega}{\sin\theta}\right].
\end{equation}
For $M^2=2$, take $r=0$ and omit the hub. For $M^2>2$, attach a zero-readout hub with the balanced rates of Section~\ref{sec:realization}. The outer probabilities are $\varepsilon/N$, the hub probability $1-\varepsilon$. Direct first-harmonic closure proves~\eqref{eq:rotation}, not merely its initial slopes. Activity is
\begin{equation}\label{eq:polygon-activity}
 a_f=\frac{\varepsilon(\alpha-r)}{1-\cos\theta}+2\varepsilon r.
\end{equation}
Rational steps $\theta\downarrow\theta_*$, with $r\downarrow0$ when a hub is present, give~\eqref{eq:frontier}. Arbitrary rational star-polygon steps are needed: nearest-neighbor angles $2\pi/N$ alone do not approximate every positive $\theta_*$. The sequence may increase its state count and lose its relaxation gap; the uniform-gap statement in Theorem~\ref{thm:zero} does not transfer to this optimization.

\IfFileExists{figures/resource_frontier.pdf}{
\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{resource_frontier.pdf}
\caption{Exact infima~\eqref{eq:frontier} at $\alpha=1$, $\omega=1/2$. Color-matched vertical dotted lines mark the strict feasibility thresholds $A_{\rm crit}$; dashed horizontal lines give the amplitude-only infima. Values on the solid curves need not be attained by a finite chain. These are deterministic evaluations of the analytic formula.}\label{fig:frontier}
\end{figure}}{}

\subsection{Radial information can change attainment}
A higher-order observation can rule out the slow radial mixing used by a minimizing sequence. Require the pointwise identity
\begin{equation}\label{eq:radial-contract}
 z=|f|^2\in\{0,M^2\},\qquad M^2>2,
\end{equation}
and write $K_z(t)=\Cov(z(X_t),z(X_0))$. Covariance normalization fixes the outer mass at $\varepsilon=2/M^2$. The measured slope determines the radial traffic
\begin{equation}\label{eq:H-beta}
 H=-\frac{2K'_z(0)}{M^4}>0,\qquad
 \beta=\alpha-\frac{HM^2}{4}.
\end{equation}
The two-radius pointwise support in~\eqref{eq:radial-contract} is an additional restriction on the admissible readouts; a covariance slope by itself does not establish it.
\begin{theorem}[Radially conditioned frontier]\label{thm:radial}
Under~\eqref{eq:rotation} and~\eqref{eq:radial-contract}, with fixed $H>0$, feasibility is equivalent to
\begin{equation}\label{eq:radial-feasible}
 \beta>0,\qquad A-H>\frac{\beta^2+\omega^2}{\beta M^2}.
\end{equation}
The entropy infimum equals
\begin{equation}\label{eq:radial-value}
\begin{aligned}
 V_H(M,A)&=2(A-H)q_H\atanh q_H,\\
 q_H&=\frac{|\omega|}{\sqrt{\beta((A-H)M^2-\beta)}}.
\end{aligned}
\end{equation}
A finite irreducible minimizer exists if and only if $\theta_H/(2\pi)$ is rational, where
\begin{equation}\label{eq:radial-angle}
 \theta_H=\arccos\!\left(1-\frac{2\beta}{(A-H)M^2}\right).
\end{equation}
\end{theorem}
The lower bound removes radial traffic and radial Dirichlet energy edge by edge before applying~\eqref{eq:area-bound}. It does not assume the outer subgraph is stationary. At equality, radial and invisible currents vanish; only then is the cycle argument used. Matching polygons have the fixed hub rate $r=HM^2/4$.

The same upper models preserve the stronger radial data
\begin{equation}\label{eq:radial-full}
 K_z(t)=2(M^2-2)e^{-\gamma t},\quad
 R_{zz}(t)=\gamma K_z(t),\quad
 \gamma=\frac{r}{1-\varepsilon},
\end{equation}
with all mixed vector/radial correlations and responses zero. Here the field for $R_{zz}$ couples to the actual function $z=|f|^2$. Thus imposing these entire radial curves does not alter the conditional infimum for that data set. Product-observable information plays an important role in other correlation-based inference bounds as well~\cite{raux2026}; it is not interchangeable with the original two-channel data.

\subsection{A seven-state example with a fixed one-time law}
Take a hexagon, $\theta=\pi/3$, $M^2>2$, and $0<|\omega|<\sqrt3\alpha$. For $0<r<\alpha-|\omega|/\sqrt3$,
\begin{equation}\label{eq:hexagon}
 k_\pm=\alpha-r\pm\omega/\sqrt3,\quad A=4\alpha/M^2,
\end{equation}
while the seven readouts and their stationary probabilities are fixed. The entire vector C/R and the visible activity $a_f=A$ are independent of $r$. Its entropy is
\begin{equation}\label{eq:hexagon-entropy}
 \sigma(r)=\frac{8|\omega|}{\sqrt3M^2}
 \atanh\!\left(\frac{|\omega|}{\sqrt3(\alpha-r)}\right).
\end{equation}
As $r\downarrow0$, this approaches the unconditioned infimum, but the hub disconnects at the limit. Fixing any positive $H=4r/M^2$ instead makes the same chain a global conditional minimizer, since $\theta_H=\pi/3$.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{seven_state_attainment.pdf}
\caption{A fixed seven-state observation law separates an infimum from an attained conditional minimum. Parameters are $\alpha=1$, $\omega=1/2$, $M^2=8$, and $A=1/2$. (a) Six readouts lie on the circle; the hub has zero readout. Each outer state has probability $1/24$ and the hub probability is $3/4$. Ring rates are $k_\pm=1-r\pm1/(2\sqrt3)$; every spoke has rates $r$ toward the hub and $r/18$ outward. (b) Varying $r$ preserves the vector C/R, this one-time law, and visible activity. The radial traffic $H=r/2$ selects a finite conditional minimizer. The open endpoint $H=0$ is the unconditioned infimum, $0.0857713\ldots$, where the hub disconnects. The plot uses the existing analytic family, not a new optimization or fitted data.}\label{fig:hexagon}
\end{figure*}

\section{When a finite observed alphabet is sufficient}\label{sec:finite}
Theorem~\ref{thm:zero} permits changing the observation alphabet. We now hold it fixed. The relevant question is not generic state aggregation, but whether aggregation retains the specified physical C/R. The following measured identity supplies that bridge.

\begin{proposition}[Measured forward closure]\label{prop:closure}
Let $\Sigma=C(0)>0$, $B=C'(0)\Sigma^{-1}$, and $E=LF-FB^\top$. Then
\begin{equation}\label{eq:gram}
 \Gamma:=-2R'(0)-C''(0)-C'(0)\Sigma^{-1}C'(0)^\top=E^*E.
\end{equation}
Thus $\Gamma=0$ if and only if $LF=FB^\top$. In particular, exact data $C=e^{tB}\Sigma$, $R=e^{tB}D$, with $D$ as in~\eqref{eq:closure-CR}, force this closure in every compatible finite realization.
\end{proposition}
This statement concerns measured derivatives, not the quality of a numerical derivative estimator. Its proof is in Appendix~\ref{app:compression}. It does not force adjoint closure.

Partition hidden states according to their identical readout $v_a$, $a=1,\ldots,m$. Define aggregate stationary probabilities and fluxes
\begin{equation}\label{eq:quotient}
\begin{aligned}
 p_a&=\sum_{i\in a}\pi_i,\qquad
 q_{ab}=\sum_{i\in a,j\in b}\pi_i k_{ij},\\
 G_{ab}&=q_{ab}/p_a\quad(a\ne b),
\end{aligned}
\end{equation}
with zero row sums for $G$. This is the stationary-flux merging used in entropy inference~\cite{skinner2021} and stationary-weighted coarse-graining~\cite{stephan2025}.

\begin{theorem}[Exact physical-data compression]\label{thm:compression}
If $LF=FB^\top$, the finite irreducible quotient~\eqref{eq:quotient} has the same one-time observation law, covariance, selected C/R at every lag, and visible activity, with
\begin{equation}\label{eq:quotient-entropy}
 \sigma(G,p)\le\sigma(L,\pi).
\end{equation}
Every jump cost depending only on ordered endpoint readouts and vanishing for identical endpoints is preserved. The quotient need not reproduce the original observed path law.
\end{theorem}
Summing the closed drift over a fiber gives
\begin{equation}\label{eq:flux-drift}
 \sum_{b\ne a}q_{ab}(v_b-v_a)=p_aBv_a.
\end{equation}
Thus the quotient has the same forward closure and stationary metric;~\eqref{eq:closure-CR} gives its physical response under its own energy tilt. The entropy comparison is the established edgewise log-sum inequality~\cite{skinner2021}, not a consequence of closure.

For the exponential physical target data in Proposition~\ref{prop:closure} and a prescribed finite alphabet, the infimum over all compatible hidden realizations therefore reduces to one state per used symbol. In flux variables it is the convex problem
\begin{equation}\label{eq:flux-objective}
 \min_{p,q}\ \Phi(q),\qquad
 \Phi(q)=\sum_{a<b}(q_{ab}-q_{ba})\log(q_{ab}/q_{ba}),
\end{equation}
subject to normalization, centering, covariance, stationary flow balance,~\eqref{eq:flux-drift}, and any linear activity/cost constraints. The objective has its usual lower-semicontinuous extended-real values at zero flux. Under a finite activity cap the closed feasible domain is compact. If a positive-probability connected bidirectional feasible point exists, mixing it with a finite-objective minimizer approximates the same infimum by irreducible models. Appendix~\ref{app:compression} separates this analytic boundary argument from the narrower formal interfaces.

The alphabet restriction is substantive. An exact 34-state rational witness improves on the corresponding four-corner square optimum by more than $171/10^6$, while changing the alphabet and one-time law. Appendix~\ref{app:alphabet-example} states the target and the scope of this comparison. Thus a fixed-alphabet optimum cannot be exported to arbitrary readout alphabets.

\subsection{Derivative-based approximate closure}
For $F^*F=I$, take $B=C'(0)$, $D=-\sym B>0$, $\kappa=\lambda_{\min}(D)$, $b=\norm B_2$, and $\epsilon=\norm E=\sqrt{\norm\Gamma_2}$. With $h_\kappa(t)=(1-e^{-\kappa t})/\kappa$,
\begin{equation}\label{eq:strong-bounds}
\begin{aligned}
 \norm{C(t)-e^{tB}}_2&\le\epsilon h_\kappa(t),\\
 \norm{R(t)-e^{tB}D}_2&\le\epsilon[1+b h_\kappa(t)].
\end{aligned}
\end{equation}
The stationary quotient has the same $B,D$ and a residual satisfying $\Gamma_G\preceq\Gamma$. Applying~\eqref{eq:strong-bounds} to both models gives their physical-data errors with $\epsilon+\epsilon_G\le2\epsilon$, while entropy still does not increase. The correlation step is standard residual/Duhamel control, familiar from operator forecasting~\cite{colbrook2023}; the response identity avoids an additional hidden-rate-dependent source norm. Appendix~\ref{app:derivative} gives the proof and a three-state example showing that the square-root dependence on $\Gamma$ cannot generally be improved.

Small curve errors, however, do not imply a small derivative residual. A reversible four-state family has a fixed two-symbol law, $C'(0)=-1$, $R(0)=1$, visible activity $1/2$, bounded total activity, and a symmetric gap bounded away from zero, yet
\begin{equation}\label{eq:rare-contrast}
 C_n,R_n\longrightarrow e^{-t}\text{ uniformly for }t\ge0,
 \qquad \Gamma_n\sim n.
\end{equation}
Its rare states have mass $n^{-3}$ and a decay scale $n^2$. Both the family and its two-state comparator have zero entropy. This is an obstruction to stable recovery of the strong derivative certificate, not an impossibility theorem for entropy inference. It motivates the filtered certificate next.

\section{Filtered certificates for actual finite models}\label{sec:filtered}
Continue with centered, whitened channels $F^*F=I$. The purpose now is to certify a finite model's physical data when a large derivative residual makes~\eqref{eq:strong-bounds} uninformative. Choose any real reference $B$ with $D_B=-\sym B>0$; it need not equal $C'(0)$. Write $\kappa=\lambda_{\min}(D_B)$, $b=\norm B_2$, and
\begin{equation}\label{eq:filtered-def}
 E=LF-FB^\top,\quad U_s=(sI-L)^{-1},\quad s>0.
\end{equation}
The drift $B$ is a reference on observable coordinates, not automatically a Markov generator. The filter rate $s$ sets a time scale $1/s$: the certificate measures a resolvent-smoothed drift defect, not the strong norm $\|E\|$. Set
\begin{equation}\label{eq:filters}
\begin{aligned}
 \Chat&=\int_0^\infty e^{-st}C(t)\,dt,\\
 \Rhat&=\int_0^\infty e^{-st}R(t)\,dt
        =s\int_0^\infty e^{-st}\chi(t)\,dt,\\
 D_0&=R(0)=F^*(-S)F,\qquad \Ws=\sym(E^*U_sE).
\end{aligned}
\end{equation}
Resolvent approaches to coarse-graining already relate invariance to reduced dynamics~\cite{stephan2025}; the useful quantity here is an energy recoverable from the selected physical C/R and a first-energy calibration.

\begin{theorem}[Observable filtered energy]\label{thm:energy}
For every $s>0$ and reference $B$,
\begin{equation}\label{eq:energy-identity}
\begin{split}
 \Ws={}&\sym\!\left(\bigl[I-(sI+B)\Chat^\top
                         -2\Rhat^\top\bigr](sI-B^\top)+B\right)\\
       &+D_0.
\end{split}
\end{equation}
The order of the noncommuting factors is part of the identity. Moreover, with $Y_+=(sI-L)^{-1}E$ and $Y_-=(sI-L^\dagger)^{-1}E$,
\begin{equation}\label{eq:energy-coercivity}
 \Ws=Y_+^*(sI-S)Y_+=Y_-^*(sI-S)Y_-\succeq0.
\end{equation}
Consequently $y=\sqrt{\norm{\Ws}_2/s}$ bounds both $\norm{Y_+}$ and $\norm{Y_-}$, and $\Ws=0$ exactly when $E=0$.
\end{theorem}
Replacing $D_0$ by a certified matrix upper bound $\overline D_0\succeq D_0$ adds exactly $\overline D_0-D_0$ to~\eqref{eq:energy-identity} and yields a safe upper energy. For example, the Euclidean bound $\norm{f_i}_2\le M$ and a genuine visible-activity cap $a_f\le A$ imply
\begin{equation}\label{eq:energy-budget}
 D_0=\frac12\sum_{i,j}\pi_i k_{ij}(f_j-f_i)(f_j-f_i)^\top
      \preceq2M^2 A I.
\end{equation}
Thus filters of $C$ and the integrated step response replace second derivatives, while a first-energy calibration or a valid upper resource bound remains necessary. A loose upper bound on $D_0$ adds its slack directly to the energy and can make the certificate uninformative even under exact closure.

Exact population data also give a canonical strictly dissipative choice
\begin{equation}\label{eq:canonical-B}
 B_s=sI-\Chat^{-1}.
\end{equation}
For this choice $F^*U_sE=0$ and
\begin{equation}\label{eq:canonical-energy}
 \mathcal W_s^{B_s}=D_{B_s}+D_0
              -2\sym[(sI-B_s)\Rhat].
\end{equation}
Appendix~\ref{app:filtered} proves invertibility and strict dissipativity. With estimated data, neither is automatic; they must be checked, or a different certified dissipative $B$ chosen.

\begin{theorem}[Uniform physical-data certificate]\label{thm:filtered-bound}
Define
\begin{equation}\label{eq:K}
\begin{aligned}
 K_B(s,t)&=1+e^{-\kappa t}+(s+b)h_\kappa(t),\\
 K_\infty&=1+(s+b)/\kappa.
\end{aligned}
\end{equation}
Then, for every $t\ge0$,
\begin{equation}\label{eq:filtered-C}
 \norm{C(t)-e^{tB}}_2\le yK_B(s,t)\le yK_\infty.
\end{equation}
For any bin width $\Delta>0$, let $R^{[\Delta]}(t)=\Delta^{-1}\int_t^{t+\Delta}R(u)\,du$, and let $R_B(t)=e^{tB}D_B$. Then
\begin{equation}\label{eq:filtered-R}
 \norm{R^{[\Delta]}(t)-R_B^{[\Delta]}(t)}_2
 \le y\left[\frac{K_\infty+1}{\Delta}
             +\frac{bK_\infty+s}{2}\right].
\end{equation}
For two actual models with the same normalized static data and a common $B$, their C and binned-R differences satisfy these bounds with $y$ replaced by $y_L+y_G$.
\end{theorem}
Related response-sufficiency questions are treated by Zheng and Lu for history-conditioned edge perturbations~\cite{zheng2026}, and convergence of reduced-model response by Galatolo, Lucarini, and Nisoli under regularization hypotheses~\cite{galatolo2026}. Here the intervention remains the fixed observed-energy tilt, and the certificate is a population a-posteriori bound for the selected finite coordinates.

The constants involve observable reference scales, the filter rate, and the bin width, but no largest hidden rate, minimum hidden probability, hidden state count, or hidden gap. A general unaveraged nonreversible response bound and optimal dependence on $\Delta$ are not asserted. Nor is filtered energy assumed to contract under a quotient: the second model's energy is computed or bounded separately.

\subsection{An endpoint-pair generator}
Suppose the finite alphabet $v_a$ has stationary probabilities $p_a>0$. At a chosen sampling lag $\tau>0$, let
\begin{equation}\label{eq:sampled-generator}
\begin{aligned}
 \mathsf P_\tau(a,b)&=\Pr(Y_0=a,Y_\tau=b),\\
 K_\tau(a,b)&=\mathsf P_\tau(a,b)/p_a,\\
 G_\tau&=(K_\tau-I)/\tau.
\end{aligned}
\end{equation}
Then $G_\tau$ is a finite irreducible generator with stationary law $p$ and escape rates at most $1/\tau$. It preserves the one-time observation law, and
\begin{align}
 a(G_\tau)&=\Pr(Y_\tau\ne Y_0)/\tau\le a_f(L),\label{eq:sampled-activity}\\
 \sigma(G_\tau)&=\KL(\mathsf P_\tau\|\mathsf P_\tau^\top)/\tau
                 \le\sigma(L).\label{eq:sampled-entropy}
\end{align}
The entropy inequality is the established endpoint/path data-processing mechanism, explicitly treated by Skinner and Dunkel~\cite[Appendix XIII]{skinner2021}. Its use with Theorem~\ref{thm:filtered-bound} supplies an additional physical-data fit certificate: evaluate $\mathcal W_s^B(G_\tau)$ for the known finite model and combine it with the measured upper bound for $L$.

This sampled generator is not the stationary-rate quotient~\eqref{eq:quotient}. Generally $e^{\tau G_\tau}\ne K_\tau$; its physical response and activity need not equal those of the hidden process. Its entropy is no larger, but it need not be entropy-optimal. Equation~\eqref{eq:sampled-entropy} uses exact population probabilities. Arbitrary smoothing or stationarization of empirical counts has no such guarantee. A finite-sample confidence construction for the true endpoint matrix is not supplied here.

\paragraph{Using the certificate.}
Fix normalized observation coordinates, a filter rate $s$, and one strictly dissipative reference $B$. Bound the hidden-model energy from the measured filters and a calibrated or upper-bounded $D_0$, including the deterministic inflation in Appendix~\ref{app:grid-reversible}. Construct $G_\tau$ from the stationary endpoint pairs and compute its own energy from this known generator, using the same $B$ and $s$. The sum $y_L+y_{G_\tau}$ gives the two-model all-lag correlation and finite-bin response error bounds in Theorem~\ref{thm:filtered-bound}; the separate entropy contraction~\eqref{eq:sampled-entropy} supplies its thermodynamic guarantee. A small hidden-model energy alone does not certify the constructed model. A large upper error is inconclusive, rather than evidence that the fit is poor.

These objects serve different purposes. The matrix $B$ defines reference curves on observable coordinates; it need not be a generator. The quotient $G$ requires instantaneous stationary inter-symbol fluxes and preserves exact C/R under closure. The generator $G_\tau$ uses endpoint pairs at one lag and requires its own filtered fit check.

\subsection{Sharper reversible behavior and a passing rare-fast example}
For scalar normalized data with $L=L^\dagger$ and fixed $D_0=\beta>0$, choose $B=-\beta$. A positive spectral measure $\mu$ has mass one and mean $\beta$, and
\begin{equation}\label{eq:rev-energy}
 \mathcal W_s=\int\frac{(r-\beta)^2}{s+r}\,d\mu(r)
             =(s+\beta)^2\Chat-(s+\beta).
\end{equation}
In this restricted class,
\begin{align}
 0\le C(t)-e^{-\beta t}
 &\le\left(\frac{s}{\beta^2}+\frac1{e\beta}\right)\mathcal W_s,
 \label{eq:rev-C}\\
 |R(t)-\beta e^{-\beta t}|
 &\le\left(1+\frac{2s}{e\beta}\right)\mathcal W_s.
 \label{eq:rev-R}
\end{align}
Vanishing $\mathcal W_s$ is equivalent to uniform all-time convergence of either full curve to its reference, at fixed $s,\beta$. Linear energy dependence is sharp within this class, whereas the nonreversible three-state family has correlation error of order $\sqrt{\mathcal W_s}$. Appendix~\ref{app:grid-reversible} proves these assertions without a maximum-rate assumption.

For the four-state family in~\eqref{eq:rare-contrast}, $s=\beta=1$ gives $0<\mathcal W_n\le1/n$ for $n\ge4$, with $n\mathcal W_n\to1$, while $\Gamma_n\sim n$. At $n=10^4$, the analytic all-time bounds~\eqref{eq:rev-C}--\eqref{eq:rev-R} against the reference $e^{-t}$ are approximately $1.36781\times10^{-4}$ and $1.73567\times10^{-4}$. A sampling lag $\tau_n=n^{-1/2}$, much larger than the hidden fast time $n^{-2}$, gives a two-state $G_{\tau_n}$ whose own energy relative to $B=-1$ also vanishes. For this actual-model comparison, the conservative bounds are larger: $0.04079431$ for all-time C and $0.08158862$ for unit-bin R. Figure~\ref{fig:rare} separates these two comparisons. Both models have zero entropy, so this example tests certification rather than positive-dissipation inference.

\IfFileExists{figures/rare_fast_certificates.pdf}{
\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{rare_fast_certificates.pdf}
\caption{Filtered certification in the reversible rare-fast family, in units where $\beta=s=1$. (a) The dimensionless derivative Gram $\Gamma_n/\beta^2$ diverges while $\mathcal W_n/\beta$ vanishes. (b) At $n=10^4$, rigorous upper errors against the exponential reference (blue) differ from the two-model bounds against the sampled generator (orange, $\tau_n=0.01$). The former use scalar reversibility and fixed first energy; the latter use both model energies and a common reference. The last row bounds unit-bin responses, not the full impulse response. Values evaluate established analytic formulas and are bounds, not observed errors or finite-trajectory estimates.}\label{fig:rare}
\end{figure*}}{}

Finally, Appendix~\ref{app:grid-reversible} supplies deterministic finite-window and finite-grid error inflation for the filters, conditional on valid measurement-error bounds and a genuine activity cap. These are not statistical confidence intervals; uncertainty in whitening and finite-field bias must be supplied separately.

\section{Discussion}\label{sec:discussion}
Complete selected correlations and infinitesimal responses can coexist with arbitrarily small entropy production when the readout law may change. An amplitude envelope prevents the rare large-amplitude mechanism. For rotational data, activity and two-radius radial information further constrain the infimum and finite attainment. These are compatibility statements for specified observations and interventions.

The two limiting constructions hold different resources fixed. Theorem~\ref{thm:zero} keeps the lifted dynamics and hub parameter fixed while amplitudes grow, retaining a positive symmetric gap. The resource sequence may instead send the hub rate to zero; its radial decay $\gamma=r/(1-\varepsilon)$ then vanishes.

Exact forward closure makes stationary-flux compression sufficient for the selected physical data, without making the observed path process Markov. Filtered certification quantifies selected-data errors. Its entropy comparison neither measures lost hidden entropy nor establishes equality of approximate-data infima at the same tolerance.

The unrestricted nonnormal resource frontier remains undetermined; fixed-alphabet optimality does not imply unrestricted optimality. General nonreversible response is certified for finite bins. First-energy bounds, normalization and valid input-error allowances remain essential; finite-sample inference and finite-field bias require separate treatment. A calibrated Cartesian diffusion is a different realization class.

\section{Verification}\label{sec:verification}
The appendices give the analytic arguments. Accepted Lean~\cite{lean4} and mathlib~\cite{mathlib} evidence covers selected finite-generator closure and compression results, derivative-based physical bounds, and the three-state sharpness and four-state derivative-instability examples in Appendix~\ref{app:derivative}. It also certifies the 34-state witness's entropy improvement beyond $171/10^6$ against the explicit single-flip square generator. Square-alphabet optimality, the varying-space variational interpretation, and zero-flux boundary arguments are analytic.

A later bounded companion verifies actual stationary-chain forward/adjoint resolvents and their common scalar quadratic residual energy, coercivity and zero-residual equivalence. The measured filtered-C/R formula, full operator-norm packaging, canonical reference, response/entropy estimates and grid inflation remain analytic, as do the universal realization and resource frontiers. The supporting verification map records exact declarations, separate acceptance histories and exclusions. No Lean compiler was run for this revision. Finite symbolic and numerical checks supplement the proofs.

\section{Contributions and availability}
Mark Gladden directed the AbPh research workflow through EQP AI. AI models contributed substantively to hypotheses, derivations, proof drafts, code, literature comparison, internal criticism, formalization and manuscript preparation. Internal model review, including blinded review, is not external human peer review. The article presents the established findings; the accompanying review adds no scientific strengthening.

\paragraph{Acknowledgments and availability.}
EQP AI supported the work. The author acknowledges the cited research and Lean/mathlib communities; citation implies no endorsement. The supporting package contains the editable article, figures, code, scientific and formal evidence, assessment and source/version index. Public deposition and journal-specific disclosures remain submission tasks.

\clearpage
\onecolumn
\appendix
\numberwithin{equation}{section}
\section{Positive realization, dilution, and the envelope bound}\label{app:positive}
\subsection{A finite positive lift of a strictly dissipative matrix}
Let $B\in\RR^{d\times d}$, $D=-\sym B>0$, $\delta=\lambda_{\min}(D)$, and $b=\norm B$. For $d\ge2$, set $q=b^2/\delta$ and $T=I+B/q$. Then
\begin{equation}
 I-T^\top T=\frac{2D}{q}-\frac{B^\top B}{q^2}\succeq\frac{\delta^2}{b^2}I.
\end{equation}
Thus $s_0=\norm T<1$. On the unit sphere with normalized surface measure $\nu$, the positive polynomial kernel
\begin{equation}
 h_m(x,y)=c_m(1+x\cdot y)^m,\qquad
 c_m^{-1}=2^m\frac{((d-1)/2)_m}{(d-1)_m},\qquad
 \rho_m=\frac{m}{m+d-1}
\end{equation}
has integral one in either variable and satisfies
\begin{equation}\label{eq:spherical-moments}
 \int y h_m(x,y)\,d\nu(y)=\rho_m x,\qquad
 \int x h_m(x,y)\,d\nu(x)=\rho_m y.
\end{equation}
Here $(a)_m$ denotes the rising factorial. To verify these identities, rotate $x$ to the first coordinate and integrate $u=x\cdot y$ against the density proportional to $(1-u^2)^{(d-3)/2}$. The beta integral gives the normalization and mean $\rho_m$; transverse coordinates vanish by reflection.

Choose $m\ge1$ with $\rho_m>s_0$, and put
\begin{equation}
 \eta=\frac{\rho_m-s_0}{2\rho_m},\qquad \rho=(1-\eta)\rho_m=\frac{\rho_m+s_0}{2}.
\end{equation}
The contraction $T/\rho$ is a convex combination of orthogonal matrices. Indeed, if $T/\rho=U\diag(s_1,\ldots,s_d)V^\top$ is a singular-value decomposition, choose independent signs $a_i\in\{-1,1\}$ with mean $s_i$. Then
\begin{equation}
 O_a=U\diag(a_i)V^\top,\qquad p_a=\prod_i\frac{1+a_i s_i}{2},\qquad
 \sum_a p_aO_a=T/\rho.
\end{equation}
Consequently the kernel
\begin{equation}\label{eq:positive-kernel}
 K(x,y)=\eta+(1-\eta)\sum_a p_a c_m(1+y^\top O_ax)^m
\end{equation}
is at least $\eta$, has both integrals equal to one, and has conditional first moments $Tx$ and $T^\top y$ in its second and first variables, respectively.

Take a positive cubature rule $\{(x_i,w_i)\}_{i=1}^N$ exact for sphere restrictions of polynomials of degree at most $m+1$. Such a rule follows from the convex-hull argument underlying positive cubature~\cite{bayer2006}; one may take $N\le\binom{d+m+1}{m+1}$, and delete zero weights. The rule includes the first and second sphere moments. Define
\begin{equation}\label{eq:finite-lift-construction}
 P_{ij}=w_jK(x_i,x_j),\qquad Q=q(P-I),\qquad Z_i=\sqrt d\,x_i^\top.
\end{equation}
Exactness gives $P\one=\one$, $wP=w$, $wZ=0$, $Z^*Z=I$, $PZ=ZT^\top$, and $P^\dagger Z=ZT$. Therefore~\eqref{eq:lift} holds. Moreover $P_{ij}\ge\eta w_j$ and $P=\eta\Pi_w+(1-\eta)\widetilde P$ for a stationary stochastic matrix $\widetilde P$. On centered functions,
\begin{equation}
 -\sym_\pi Q\succeq q\eta I,
 \qquad \sum_{j\ne i}Q_{ij}=q(1-P_{ii})\le q.
\end{equation}
The argument is finite-dimensional and does not use eigenvectors of $B$. For $d=1$, $B=-\alpha$ is realized directly by a symmetric two-state chain with rates $\alpha/2$, weights $1/2$, and readouts $\pm1$; one can use $q=\alpha$, $\eta=1/2$. For a one-state target, the centered observations all vanish. A symmetric two-state chain with zero readouts realizes the same zero correlations and responses.

For a general target chain, its full centered space is invariant under both $L_0$ and $L_0^\dagger$. An orthonormal basis $Z_0$ therefore gives the matrix $B$ and representation~\eqref{eq:target-representation}. The stationary Dirichlet form is positive on that space because the underlying graph is connected. Applying the lift and then the fixed linear observation map $H$ proves the required complete-chain replacement. This preserves selected linear observables, not their products or their pointwise range.

\subsection{The hub construction and its uniform controls}
Take $r=q\eta/2$ and $\overline Q$ from~\eqref{eq:compensate}. Its off-diagonal entries satisfy $\overline Q_{ij}\ge(q\eta-r)w_j>0$. The active--hub flows are balanced under~\eqref{eq:hub-law}. On the subspace of active functions with $w$-mean zero and hub value zero, the full generator and adjoint act as $Q$ and $Q^\dagger$, since the active exit $-rI$ cancels the $+rI$ in $\overline Q$. The normalized inner product on this subspace is multiplied by $\varepsilon$, and the factor $\varepsilon^{-1/2}$ in $F_\varepsilon$ cancels it. Both identities in~\eqref{eq:hub-result} follow from~\eqref{eq:CR}.

The active escape rate is
\begin{equation}
 q(1-P_{ii})-r(1-w_i)+r=q(1-P_{ii})+rw_i\le q,
\end{equation}
and the hub escape is $\varepsilon r/(1-\varepsilon)\le r$. Orthogonal to constants, stationary $L^2$ splits into the active centered subspace and one active--hub contrast. The symmetric gap on the former is at least $q\eta$; the latter has eigenvalue $-r/(1-\varepsilon)$. Thus the full symmetric gap is at least $r$. All active stationary flows are scaled by $\varepsilon$, while hub flows are balanced, proving $\sigma_\varepsilon=\varepsilon\sigma(\overline Q,w)$. The number of states is $N+1$, independent of $\varepsilon$, but need not be the target's original number plus one.

For a concrete defective case, the retained exact check treats $B=\left(\begin{smallmatrix}-1&3/5\\0&-1\end{smallmatrix}\right)$ with $q=3/2$, $m=4$, $\rho_m=4/5$, $\eta=1/12$, six circle cubature nodes, $r=1/16$, and $\varepsilon=1/7$. Its seven-state algebraic realization is supplied with the reproducibility material. This finite check illustrates, but does not prove, the arbitrary-matrix construction.

\subsection{An envelope bound from stationary edge currents}
Let $A_0=(L-L^\dagger)/2$, $g=f_b$, and $u=P_tf_a$. From~\eqref{eq:CR},
\begin{equation}
 \Delta_{ab}(t)=-\langle u,A_0g\rangle_\pi.
\end{equation}
Subtract the midpoint of the range of $f_a$ from $u$; this does not change the pairing, and the Markov property gives $|u_i|\le\rho_a$. For an oriented listing of unordered edges, stationarity of $J$ implies
\begin{equation}
 \langle u,A_0g\rangle_\pi
 =\frac12\sum_{i<j}J_{ij}(u_i g_j-u_jg_i)
 =\sum_{i<j}J_{ij}\frac{u_i+u_j}{2}(g_j-g_i).
\end{equation}
The second equality uses $\sum_{i<j}J_{ij}(u_jg_j-u_ig_i)=0$. Since
\begin{equation}
 \sigma\ge2\sum_{i<j}\frac{J_{ij}^2}{T_{ij}},\qquad
 R_{bb}(0)=\frac12\sum_{i<j}T_{ij}(g_j-g_i)^2,
\end{equation}
Cauchy--Schwarz proves~\eqref{eq:envelope}. If $R_{bb}(0)=0$, connectedness makes $g$ constant, so its defect vanishes. For a fixed nonzero defect, $\rho_a\le M$ gives a positive multiple of $M^{-2}$. Conversely, let $M_*$ be the maximum absolute component of the fixed lifted readout and choose $\varepsilon=(M_*/M)^2\le1/2$. The diluted model respects every component envelope and has entropy $\sigma(\overline Q,w)M_*^2/M^2$. This proves the two-sided order in~\eqref{eq:inverse-square}, without identifying its best constant.

\section{Exact resource frontiers and their equality cases}\label{app:resources}
\subsection{Edge inequalities with a visible-activity cap}
All sums in this subsection run over unordered visible edges. Set $a=\sum T$, $Q_J=\sum J^2/T$, and $D_s=\sum Ts^2$. The stationary Dirichlet identity and antisymmetric slope give $\sum Td^2=2e$ and $\sum Js=h$. Summing~\eqref{eq:geometric-slack}, and then applying Cauchy--Schwarz to $d^2$, gives
\begin{equation}
 D_s\le M^2\sum Td^2-\frac14\sum Td^4
 \le2eM^2-e^2/a,
 \qquad h^2\le Q_JD_s.
\end{equation}
Bidirectionality implies $|J|<T$ on every active edge, so $Q_J<a$. For $h\ne0$, these inequalities imply the strict threshold
\begin{equation}\label{eq:edge-feasible}
 a>\frac{e^2+h^2}{2eM^2}.
\end{equation}
The edge entropy is $T\phi((J/T)^2)$, where
\begin{equation}
 \phi(u)=2\sqrt u\atanh\sqrt u
        =2\sum_{m=0}^\infty\frac{u^{m+1}}{2m+1},\qquad 0\le u<1.
\end{equation}
This function is strictly increasing and strictly convex. Jensen's inequality with weights $T/a$ yields
\begin{equation}\label{eq:edge-entropy}
 \sigma\ge a\phi(Q_J/a)\ge 2a q(a)\atanh q(a),\qquad
 q(a)=\frac{|h|}{\sqrt{2aeM^2-e^2}}.
\end{equation}
This use of convexity is the standard entropy--traffic mechanism~\cite{vo2022}. To see that the last expression strictly decreases with $a$ on its domain, put $d_0=e/(2M^2)>0$ and $k_0=h^2/(2eM^2)>0$. Its series is
\begin{equation}
 2\sum_{m\ge0}\frac{k_0^{m+1}}{2m+1}\frac{a}{(a-d_0)^{m+1}}.
\end{equation}
Every summand is strictly decreasing, since the derivative of $a/(a-d_0)^{m+1}$ is $-(ma+d_0)/(a-d_0)^{m+2}$. Thus $a\le A$ gives the stated cap-dependent bound. With $e=2\alpha$ and $h=2\omega$, this is~\eqref{eq:frontier}. The covariance trace gives $M^2\ge\EE|f|^2=2$, and~\eqref{eq:edge-feasible} gives the other necessary condition in~\eqref{eq:feasibility}.

Equality in the cap bound requires $a=A$, zero entropy on invisible edges, and equality at every intermediate step. In particular all visible endpoints lie on the outer circle, all visible chords have the same length, $|J|/T$ is constant and nonzero, and $J/T$ is proportional to the signed area $s$. These are equality conditions, not assumptions on a general competitor.

\subsection{Exact upper sequences and finite attainment}
For the polygon construction~\eqref{eq:polygon}--\eqref{eq:polygon-rates}, let
\begin{equation}
 S_\theta=\frac{\alpha-r}{1-\cos\theta},\qquad d_\theta=\frac{\omega}{\sin\theta}.
\end{equation}
The rates are positive exactly when $S_\theta>|d_\theta|$, or $\alpha-r>|\omega|\tan(\theta/2)$. The first harmonic has ring drift $-(\alpha-r)f+\omega J_2f$, with $J_2=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$; the hub exit contributes $-rf$. The reverse harmonic changes the sign of the rotation. The normalized stationary covariance is $I$, since $\varepsilon M^2/2=1$. Hence both the target correlation and its physical response hold at every lag. Balanced hub edges contribute no entropy, and the exact cost is
\begin{equation}\label{eq:polygon-cost}
 \sigma=\varepsilon d_\theta\log\frac{S_\theta+d_\theta}{S_\theta-d_\theta}.
\end{equation}
Feasibility ensures
\begin{equation}
 0<\theta_*<2\arctan(\alpha/|\omega|)<\pi.
\end{equation}
Choose rational steps $\theta_n>\theta_*$ decreasing to $\theta_*$ within this interval. For $M^2=2$, set $r_n=0$. For $M^2>2$, put $u_n=1-\cos\theta_n$, $a_{0,n}=\varepsilon\alpha/u_n<A$, and take
\begin{equation}\label{eq:rn-choice}
 0<r_n\le\min\left\{
 \frac{\alpha-|\omega|\tan(\theta_n/2)}4,
 \frac{A-a_{0,n}}{2\varepsilon(2+1/u_n)},\frac{\alpha}{n^2}\right\}.
\end{equation}
Then all rates are positive, the model is irreducible, $r_n\to0$, and its activity is at most $A$ because
$|a_f-a_{0,n}|\le\varepsilon r_n(2+1/u_n)$.
Taking the limit in~\eqref{eq:polygon-cost} proves the matching upper bound and sufficiency of the domain. No limit model is presumed irreducible.

For $M^2>2$, the fixed covariance trace forces some occupied state strictly inside the disk. Connectedness then forces a visible edge with an interior endpoint, possibly after traversing equal-readout edges. Its geometric slack is strictly positive, ruling out equality. For $M^2=2$, every state lies on the circle. The equality conditions make each positive-current visible edge advance by the same oriented angle $\theta_*$, with orientation fixed by $\omega$; invisible currents vanish. A nonzero divergence-free finite current contains a directed cycle. Its closure requires $m\theta_*=2\pi k$ for integers $m,k$, even when several hidden states carry the same readout. Conversely a coprime rational star polygon at $\theta_*$, with no hub, attains every inequality. This proves~\eqref{eq:rational-angle}.

Letting $A\to\infty$ in the lower bound gives $2\omega^2/(\alpha M^2)$. For matching realizations take $\theta=2\pi/N\to0$ and $r\to0$ when a hub is required; the rate formula and~\eqref{eq:polygon-cost} give the same limit. Every finite model has finite visible activity, for which~\eqref{eq:frontier} is strictly larger. Thus the amplitude-only value is unattained, and approaching it at fixed $M$ requires unbounded visible activity. This last statement does not, by itself, force the number of states to diverge.

\subsection{Subtracting measured radial traffic}
Under~\eqref{eq:radial-contract}, radial-crossing edges have $d^2=M^2$ and $s=0$. The scalar Dirichlet identity gives
\begin{equation}
 -K'_z(0)=\frac12\sum_{i<j}T_{ij}(z_j-z_i)^2=\frac{M^4H}{2}.
\end{equation}
The outer-to-outer edge arrays therefore satisfy
\begin{equation}
 \sum_{\rm out}Td^2=4\alpha-HM^2=4\beta,
 \quad \sum_{\rm out}Js=2\omega,
 \quad a_{\rm out}=a_f-H\le A-H.
\end{equation}
Applying the preceding edge inequalities with $e_{\rm out}=2\beta$ proves~\eqref{eq:radial-value}, after discarding the nonnegative radial and invisible entropy. No stationarity of the outer subgraph is used: its currents can have sources and sinks at radial edges. Nonzero circulation forces $\beta>0$ and the strict threshold in~\eqref{eq:radial-feasible}.

In the upper construction, set $r=HM^2/4$ once and for all. The radial traffic is $2\varepsilon r=H$, and the outer decay parameter is $\beta=\alpha-r$. Explicitly,
\begin{equation}
 a_f(\theta)=H+\frac{\varepsilon\beta}{1-\cos\theta},\qquad
 a_f(\theta_H)=A,\qquad
 \theta_H<2\arctan(\beta/|\omega|).
\end{equation}
Thus rational steps approaching $\theta_H$ from above inside this positivity interval have $a_f<A$ and approach~\eqref{eq:radial-value}. If $\theta_H/(2\pi)$ is rational, the limiting polygon itself is an irreducible minimizer, because $r>0$. Conversely equality requires zero radial and invisible currents; the remaining outer current is now divergence-free, and the same finite-cycle argument forces rationality of $\theta_H/(2\pi)$.

The radial coordinate forms an autonomous balanced two-level chain with outer-to-center rate $r$ and reverse rate $\varepsilon r/(1-\varepsilon)$. It has variance $2(M^2-2)$ and nonzero decay $\gamma=r/(1-\varepsilon)$. This proves~\eqref{eq:radial-full}. Circular symmetry makes its mixed correlations and responses with the first harmonic vanish. Thus the matching sequence respects the full additional radial data, not only the slope used in the lower bound. Specializing to $\theta=\pi/3$ gives~\eqref{eq:hexagon}--\eqref{eq:hexagon-entropy} and the seven-state comparison.

\section{Measured closure and the fixed-alphabet program}\label{app:compression}
\subsection{The derivative Gram and the physical source}
For clarity, differentiate the tilted forward rates directly. If $K'_b$ is the derivative of the row generator in field direction $b$, then at state $j$,
\begin{equation}
 \frac{(\pi K'_b)_j}{\pi_j}
 =\frac12\sum_{i\ne j}\frac{\pi_i k_{ij}}{\pi_j}(f_b(j)-f_b(i))
  -\frac12\sum_{i\ne j}k_{ji}(f_b(i)-f_b(j))
 =-Sf_b(j).
\end{equation}
This establishes the response convention independently of any closure assumption, in the potential-perturbation setting of Ref.~\cite{baiesi2009}.

Differentiating~\eqref{eq:CR} at zero gives
\begin{equation}
 C'(0)=(LF)^*F,\quad C''(0)=(L^2F)^*F,\quad
 R'(0)=-(LF)^*SF.
\end{equation}
Because $(LF)^*L^\dagger F=(L^2F)^*F$, one obtains
\begin{equation}\label{eq:raw-gram}
 -2R'(0)-C''(0)=(LF)^*LF.
\end{equation}
Let $\mathcal P=F\Sigma^{-1}F^*$ be the orthogonal projection onto the channel span. For $B=C'(0)\Sigma^{-1}$, $\mathcal P LF=FB^\top$. Therefore
\begin{equation}
 E^*E=(LF)^*(I-\mathcal P)LF
 =-2R'(0)-C''(0)-C'(0)\Sigma^{-1}C'(0)^\top.
\end{equation}
Strictly positive stationary weights imply $E^*E=0$ exactly when $E=0$ pointwise. For exponential physical target data~\eqref{eq:closure-CR}, substituting their derivatives makes this matrix zero. Conversely $E=0$ gives~\eqref{eq:closure-CR}. No inference of adjoint closure is made.

\subsection{Stationary-flux compression}
Let $J$ lift functions on the distinct observed symbols to functions constant on their fibers. It is an isometry from $L^2(p)$ into $L^2(\pi)$, its adjoint takes conditional stationary expectations, and the generator~\eqref{eq:quotient} is $G=J^*LJ$. If $F=Jf$ and $LF=FB^\top$, then
\begin{equation}
 Gf=J^*LF=fB^\top.
\end{equation}
The finite quotient has stationary law $p$, is irreducible and bidirectional, and has the same covariance. The physical tilt on the quotient is again defined from its own symbol values. The closure identity thus preserves the entire selected physical C/R, not merely a matrix transfer function. Every jump between distinct fibers is visible in the quotient; summing its flows preserves $a_f$ and any cost depending only on the ordered pair of observed symbols.

For fibers $a,b$, apply the log-sum inequality to $x_{ij}=\pi_i k_{ij}$ and $y_{ij}=\pi_jk_{ji}$ over $i\in a,j\in b$:
\begin{equation}
 \sum_{i\in a,j\in b}x_{ij}\log\frac{x_{ij}}{y_{ij}}
 \ge q_{ab}\log\frac{q_{ab}}{q_{ba}}.
\end{equation}
Add both directions and then all distinct fiber pairs. Internal edges have nonnegative entropy. This proves entropy contraction, the standard state-merging mechanism~\cite{skinner2021}. It is not an equality statement about hidden entropy or a proof that the observed path law is Markov.

\subsection{The closed flux optimization and its boundary}
For distinct fixed vectors $v_1,\ldots,v_m$, use variables $p_a\ge0$ and $q_{ab}\ge0$ for $a\ne b$. Impose
\begin{equation}\label{eq:program-full}
 \begin{gathered}
 \sum_a p_a=1,\qquad \sum_a p_av_a=0,\qquad
 \sum_a p_av_av_a^\top=\Sigma,\\
 \sum_{b\ne a}q_{ab}=\sum_{b\ne a}q_{ba},\qquad
 \sum_{b\ne a}q_{ab}(v_b-v_a)=p_aBv_a,\qquad
 \sum_{a\ne b}q_{ab}\le A.
 \end{gathered}
\end{equation}
One may instead fix the $p_a$, or add compatible linear one-time and flux constraints. Minimize the convex lower-semicontinuous extended-real function
\begin{equation}
 \Phi(q)=\sum_{a<b}(q_{ab}-q_{ba})\log(q_{ab}/q_{ba}),
\end{equation}
with value zero at $(0,0)$ and $+\infty$ when exactly one argument is zero. Compactness follows from the probability simplex and the finite total-flux cap. Thus a nonempty feasible set has a minimum; a finite value requires a finite-entropy feasible point.

When $p>0$ and the bidirectional support is connected, $G_{ab}=q_{ab}/p_a$ defines an admissible generator, and~\eqref{eq:program-full} gives its exact closure. Conversely every admissible hidden realization with this alphabet compresses into such a feasible point with no greater entropy. This is the precise reduction to a fixed-alphabet flux problem; it is not an optimization over arbitrary alphabets.

There is a boundary qualification. A minimizing point of the closed program can have zero probabilities, disconnected support, or finite nonzero flux variables at a zero-probability symbol. It need not itself define an admissible finite-rate irreducible generator. Suppose, however, that the same affine constraints admit a reference point with positive probabilities and connected bidirectional support and finite entropy. Mixing that point with any finite-entropy closed minimizer gives positive probabilities, connected bidirectional support, and feasible fluxes. Convexity bounds the mixture's entropy above by the corresponding mixture of costs, so its values converge to the closed minimum. Hence the closed minimum equals the irreducible-class infimum under this explicit reference-feasibility assumption. This argument does not turn nonattainment into attainment. These extended-boundary and variational steps are analytic, beyond the accepted finite-domain Lean declarations.

\subsection{Why the prescribed alphabet matters}\label{app:alphabet-example}
For the nonnormal target
\begin{equation}\label{eq:nonnormal-example}
 B_\delta=\begin{pmatrix}-1-\delta&-1/2\\1/2&-1+\delta\end{pmatrix},
 \qquad \delta=1/5,\qquad M^2=2,\qquad A=1,
\end{equation}
the retained 34-state rational witness has covariance $I$, forward closure, and entropy $0.588238380263\ldots$, below the corresponding four-corner square optimum $0.588410065949\ldots$. Its alphabet and one-time law differ from the square's.

For the square $(s,t)\in\{\pm1\}^2$, centering and covariance $I$ force mass $1/4$ at each corner. Average feasible fluxes under central inversion. This preserves~\eqref{eq:program-full} and cannot increase entropy by convexity. If $d_{st}$ is the double-flip rate, forward closure fixes the single-flip rates to $(1+\delta+st/2)/2-d_{st}$ and $(1-\delta-st/2)/2-d_{st}$. Inversion pairs opposite corners. Stationarity then equates the two opposite-pair double-flip rates, since the total incoming single-flip rate at $(s,t)$ must equal the total outgoing one. Thus all four double-flip rates equal $d\ge0$. The double flips are reversible. Increasing $d$ reduces both fluxes on each side edge by $d/4$ from their values at $d=0$, preserving the nonzero current and increasing its entropy cost. A vanishing reverse flux gives infinite cost. At $d=0$ the square is connected, bidirectional, and has activity one, so it attains the square minimum.

The accepted formal enclosure compares the rational witness with that explicit $d=0$ generator and gives a gap greater than $171/10^6$. The square-minimality step is the analytic argument above. The supplied exact data and feasibility checker certify the 34-state witness. The unrestricted alphabet infimum stays open.

\section{Derivative-based certificates and their sharp examples}\label{app:derivative}
\subsection{Residual control of the actual response}
Assume $F^*F=I$, $B=C'(0)$, $D=-\sym B>0$, and $E=LF-FB^\top$. Define
\begin{equation}
 T(t)=(P_tE)^*F,\qquad N(t)=(P_tF)^*E.
\end{equation}
Stationary $L^2$ contraction gives $\norm{T(t)},\norm{N(t)}\le\epsilon=\norm E$. Commuting $L$ with its own semigroup gives
\begin{equation}\label{eq:C-dynamics}
 C'(t)=BC(t)+T(t),\qquad
 C(t)-e^{tB}=\int_0^t e^{(t-u)B}T(u)\,du.
\end{equation}
Since $\norm{e^{tB}}\le e^{-\kappa t}$, this proves the first inequality in~\eqref{eq:strong-bounds}. For the response, move $L^\dagger$ from the second factor of~\eqref{eq:CR} to the first to obtain
\begin{equation}\label{eq:response-identity}
 2R(t)=-C'(t)-C(t)B^\top-N(t)
       =-BC(t)-C(t)B^\top-T(t)-N(t).
\end{equation}
The reference satisfies $-[Be^{tB}+e^{tB}B^\top]/2=e^{tB}D$. Subtracting it gives the second bound without introducing $\norm{SF}$ or requiring adjoint closure.

For the stationary quotient $G=J^*LJ$, the same covariance, initial slope, and $D$ follow without assuming $E=0$. Moreover
\begin{equation}
 E_G=Gf-fB^\top=J^*E,\qquad
 \Gamma_G=E^*JJ^*E\preceq E^*E.
\end{equation}
Apply the preceding bounds to both models and use the triangle inequality. Entropy contraction is independent of these errors. If the hidden model already fits recorded data within tolerances $\xi_C,\xi_R$, the quotient fits within enlarged all-time tolerances $\xi_C+2\epsilon/\kappa$ and $\xi_R+2\epsilon(1+b/\kappa)$. This is an inclusion into a larger feasible class, not equality of same-tolerance thermodynamic optima.

\subsection{A three-state square-root example}
For $0\le u\le1$, use uniform stationary probabilities and the off-diagonal rates
\begin{equation}\label{eq:three-state-rates}
 \begin{array}{lll}
 L_{12}=1/4+u/12,&L_{13}=1/3-u/6,&L_{21}=5/12-u/12,\\
 L_{23}=1/3+u/6,&L_{31}=1/6,&L_{32}=1/2.
 \end{array}
\end{equation}
The diagonal enforces zero row sums. With
\begin{equation}
 F=(1,1,-2)^\top/\sqrt2,\quad
 H=\sqrt{3/2}(1,-1,0)^\top,\quad k=1/\sqrt{12},
\end{equation}
these are centered orthonormal functions and direct multiplication gives
\begin{equation}
 LF=-F+kuH,\quad LH=kF-H,\quad B=-1,\quad E=kuH,\quad\Gamma=u^2/12.
\end{equation}
Writing $\zeta=\sqrt{u/12}$, exponentiation of this two-dimensional block and the physical source give
\begin{equation}\label{eq:three-state-curves}
 C_u(t)=e^{-t}\cosh(\zeta t),\qquad
 R_u(t)=e^{-t}\left[\cosh(\zeta t)-\frac{\zeta(1+u)}2\sinh(\zeta t)\right].
\end{equation}
The quotient on the two distinct values of $F$ has probabilities $(2/3,1/3)$ and generator
$G=\left(\begin{smallmatrix}-1/3&1/3\\2/3&-2/3\end{smallmatrix}\right)$, with $C_G=R_G=e^{-t}$. At fixed $t$,
\begin{equation}
 C_u(t)-e^{-t}=\frac{u t^2e^{-t}}{24}+O(u^2),\qquad
 R_u(t)-e^{-t}=\frac{u(t^2-t)e^{-t}}{24}+O(u^2).
\end{equation}
Choosing $t=1$ for correlation and $t=2$ for response proves order $\sqrt\Gamma$, not order $\Gamma$.

This is not only a limitation of that quotient. Any irreducible two-state chain on the same observed law has normalized correlation $c(t)=e^{-\lambda t}$ and hence $c(2t)=c(t)^2$. In contrast,
\begin{equation}
 C_u(2t)-C_u(t)^2=e^{-2t}\sinh^2(\zeta t).
\end{equation}
If both errors at $t$ and $2t$ are at most $a$, their correlations have absolute value at most one, so the right side is at most $3a$. This proves an order-$u$ lower bound for every such two-state fit. At $u=0$, forward closure holds, while $L^\dagger F=-F+kH$ is not closed; this also verifies the distinction between forward and adjoint closure.

\subsection{A fixed-law rare-fast reversible family}
Let $n\ge4$, $p=n^{-3}$, $\lambda=n^2$, $u_0=p/(1-p)$, and $a_n=1+p(\lambda-1)$. States are $(x,y)\in\{-1,1\}\times\{0,1\}$. Before normalization, the layer changes $0\to1$ at rate $u_0$ and $1\to0$ at rate one. The sign flips at rate $1/2$ in layer zero and $\lambda/2$ in layer one. Divide every rate by $a_n$. The stationary law is
\begin{equation}
 \pi(x,0)=(1-p)/2,\qquad \pi(x,1)=p/2,
\end{equation}
and the observed function is $f(x,y)=x$. Detailed balance holds on every edge.

The observed law is fixed and normalized, $C'_n(0)=-1$, $R_n(0)=1$, and
\begin{equation}\label{eq:rare-gram}
 \Gamma_n=\frac{p(1-p)(\lambda-1)^2}{a_n^2}\sim n.
\end{equation}
Visible activity is exactly $1/2$, total activity is $1/2+2p/a_n<1$, and the stationary quotient is the fixed telegraph generator with rates $1/2$. The even-in-$x$ contrast has decay $(1+u_0)/a_n$. On the odd sector the positive decay operator is
\begin{equation}\label{eq:rare-decay}
 \frac1{a_n}\left[\diag(1,\lambda)-Q_y\right],\qquad
 Q_y=\begin{pmatrix}-u_0&u_0\\1&-1\end{pmatrix}.
\end{equation}
It is self-adjoint in the stationary layer inner product and bounded below by $I/a_n$. Since $a_n\le5/4$, the full symmetric gap is at least $4/5$.

Let $r_j\ge1$ be the unnormalized odd decay rates and $w_j\ge0$ their spectral weights for the constant layer function. They have total mass one and mean $a_n$. Therefore
\begin{equation}
 C_n(t)=\sum_jw_je^{-r_jt/a_n},\qquad
 R_n(t)=\sum_jw_j(r_j/a_n)e^{-r_jt/a_n},\qquad
 \sum_jw_j|r_j/a_n-1|\le\frac{2(a_n-1)}{a_n}.
\end{equation}
For rates at least $1/a_n$, the uniform-in-time Lipschitz constant of $e^{-rt}$ in $r$ is at most $a_n/e$; that of $re^{-rt}$ is at most one. Hence
\begin{equation}\label{eq:rare-uniform}
 \sup_{t\ge0}|C_n(t)-e^{-t}|\le\frac{2(a_n-1)}e,\qquad
 \sup_{t\ge0}|R_n(t)-e^{-t}|\le\frac{2(a_n-1)}{a_n}.
\end{equation}
Both tend to zero although~\eqref{eq:rare-gram} diverges. The escaping quantities are the maximum microscopic rate and reciprocal rare-state probability, not state count, readout size, mean activity, or relaxation time. A path-coupling consequence is preserved in the deferred note; neither this example nor its zero-entropy comparator establishes a dissipation-estimation impossibility.

\section{Filtered physical-observation certificates}\label{app:filtered}
\subsection{Observable identity and two-sided resolvent control}
Let $K=F^*U_sF=\Chat^\top$, $B_0=(LF)^*F$, and $J_0=F^*L^\dagger U_sF$. Transposing the integrated physical-response identity gives
\begin{equation}
 2\Rhat^\top=-J_0-F^*LU_sF,\qquad J_0=I-sK-2\Rhat^\top.
\end{equation}
Since $U_s$ commutes with $L$,
\begin{equation}
 U_sE=U_sF(sI-B^\top)-F,\qquad
 E^*U_sE=(J_0-BK)(sI-B^\top)+B-B_0.
\end{equation}
Taking symmetric parts and using $-\sym B_0=D_0$ proves~\eqref{eq:energy-identity}. This derivation keeps the order of all matrix factors.

For $Y_+=U_sE$, substitute $E=(sI-L)Y_+$ into $\sym(E^*Y_+)$. This gives $Y_+^*(sI-S)Y_+$. Also $\sym(E^*U_sE)=\sym(E^*U_s^\dagger E)$, so the same argument for $Y_-=(sI-L^\dagger)^{-1}E$ gives the second expression in~\eqref{eq:energy-coercivity}. Both dominate $sY_\pm^*Y_\pm$. Thus the same observable energy controls both directions, and zero energy is equivalent to exact forward closure. An upper bound on $D_0$ adds a positive-semidefinite matrix to the energy expression; it is not necessary to identify the true $D_0$ if such an upper bound is available.

\subsection{The canonical reference is strictly dissipative}
Put $Z=U_sF$ and $K=F^*Z$. Since $(sI-L)Z=F$,
\begin{equation}
 \sym K=sZ^*Z+Z^*(-S)Z>0.
\end{equation}
Indeed $Z$ has independent centered columns, and $-S$ is strictly positive on centered functions. Therefore $K$ and $\Chat$ are invertible. Because $F$ is an isometry, $Z^*Z\succeq K^*K$, and hence
\begin{equation}
 \sym K-sK^*K>0.
\end{equation}
Congruence by $K^{-1}$ gives $\sym K^{-1}-sI>0$. Transposing shows $D_{B_s}=-\sym(sI-\Chat^{-1})>0$. For $B=B_s$, $sI-B_s^\top=K^{-1}$, so $U_sE=ZK^{-1}-F$ and $F^*U_sE=0$. Substituting this relation into the energy identity gives~\eqref{eq:canonical-energy}. These are population identities; an estimated inverse requires its own stability check.

\subsection{All-lag correlation and finite-bin response}
Let $Y_+=U_sE$ and $Z_+(t)=(P_tY_+)^*F$. Its norm is at most $y$. Since $E=(sI-L)Y_+$,
\begin{equation}
 T(t)=(P_tE)^*F=sZ_+(t)-Z_+'(t).
\end{equation}
Insert this in~\eqref{eq:C-dynamics} and integrate by parts. For $\mathcal D(t)=C(t)-e^{tB}$,
\begin{equation}\label{eq:filtered-duhamel}
 \mathcal D(t)=e^{tB}Z_+(0)-Z_+(t)
       +\int_0^t e^{(t-u)B}(sI-B)Z_+(u)\,du.
\end{equation}
The norm is at most $y[1+e^{-\kappa t}+(s+b)h_\kappa(t)]$. Since $b\ge\kappa$, the supremum of this expression is at most $yK_\infty$.

For response, let $Y_-=(sI-L^\dagger)^{-1}E$ and $Z_-(t)=(P_tF)^*Y_-$. Then $\norm{Z_-(t)}\le y$ and
\begin{equation}
 N(t)=(P_tF)^*E=sZ_-(t)-Z_-'(t).
\end{equation}
Subtracting the reference from the first form of~\eqref{eq:response-identity} and integrating over $[t,t+\Delta]$ gives
\begin{equation}
 2\int_t^{t+\Delta}(R-R_B)
 =-\mathcal D(t+\Delta)+\mathcal D(t)
  -\int_t^{t+\Delta}\mathcal D(u)B^\top\,du
  -s\int_t^{t+\Delta}Z_-(u)\,du+Z_-(t+\Delta)-Z_-(t).
\end{equation}
The five contributions are bounded by $2yK_\infty$, $\Delta b yK_\infty$, $s\Delta y$, and $2y$, respectively. Division by $2\Delta$ gives~\eqref{eq:filtered-R}. The two-model conclusion is a triangle inequality around the same $B$. It assumes neither a contraction of filtered energy under compression nor exact equality of either model's initial drift to $B$.

\subsection{The generator from stationary endpoint pairs}
For a finite irreducible hidden chain, every entry of $P_\tau=e^{\tau L}$ is positive for $\tau>0$. Every pair of used observed symbols therefore has positive population joint probability. Equation~\eqref{eq:sampled-generator} defines a positive stochastic matrix with stationary law $p$, hence an irreducible row generator with escapes $(1-K_\tau(a,a))/\tau\le1/\tau$.

If endpoints differ, at least one visible jump occurred during the interval. Stationarity and the expected jump count thus give~\eqref{eq:sampled-activity}. The generator's off-diagonal flows are $\mathsf P_\tau(a,b)/\tau$. Substituting them into~\eqref{eq:entropy}, and noting that diagonal terms vanish, gives
\begin{equation}
 \sigma(G_\tau,p)=\frac1\tau\sum_{a,b}\mathsf P_\tau(a,b)
       \log\frac{\mathsf P_\tau(a,b)}{\mathsf P_\tau(b,a)}.
\end{equation}
For a stationary all-even chain, the relative entropy of its length-$\tau$ path law against its time reversal is $\tau\sigma(L,\pi)$. Mapping paths to the two observed endpoints and applying data processing proves~\eqref{eq:sampled-entropy}; this is the known temporal coarse-graining mechanism~\cite[Appendix XIII]{skinner2021}. This proof says nothing about an arbitrary regularized empirical endpoint matrix. Nor does the construction solve a matrix-embedding problem: $G_\tau=(K_\tau-I)/\tau$ is a legitimate generator regardless of whether $K_\tau$ is embeddable, and it generally has a different time-$\tau$ transition matrix.

\section{Finite-grid filters and reversible refinements}\label{app:grid-reversible}
\subsection{Deterministic filter error inflation}
Assume exact centering and whitening, the Euclidean bound $\norm{f_i}_2\le M$, and a valid upper cap $a_f\le A$ on actual visible activity. Put $\ell=2M^2A$. Stationary contraction gives $\norm{C(t)}\le1$. The weak edge expressions for $C'$ and $R$, together with the range bound on $P_tf$, give
\begin{equation}
 \norm{C'(t)}\le\ell,\qquad \norm{R(t)}\le\ell,\qquad
 \norm{\chi(t)}\le\ell t.
\end{equation}
For example the stationary Dirichlet pairing in $R$ is one half the ordered-edge sum of the two observable differences. Each difference has norm at most $2M$, and invisible jumps have zero second difference. For $C'$, use the generator difference for one factor and the bound $M$ for the other. Thus both $C$ and $\chi$ are $\ell$-Lipschitz, with no maximum microscopic rate.

Take $T=Jh$, knots $t_j=jh$, and weights $w_j=(e^{-st_j}-e^{-st_{j+1}})/s$. If the supplied knot values $\widetilde C_j,\widetilde\chi_j$ have uniform operator-norm errors at most $e_C,e_\chi$, set
\begin{equation}
 \widetilde C_s=\sum_{j=0}^{J-1}w_j\widetilde C_j,\qquad
 \widetilde R_s=s\sum_{j=0}^{J-1}w_j\widetilde\chi_j.
\end{equation}
The quadrature and tail errors obey
\begin{align}
 \norm{\widetilde C_s-\Chat}&\le d_C
 :=\frac{(e_C+\ell h)(1-e^{-sT})+e^{-sT}}s,\label{eq:grid-C}\\
 \norm{\widetilde R_s-\Rhat}&\le d_R
 :=(e_\chi+\ell h)(1-e^{-sT})+\ell e^{-sT}(T+1/s).\label{eq:grid-R}
\end{align}
The tail estimates use only $\norm C\le1$ and $\norm\chi\le\ell t$, not a hidden mixing estimate.

For a fixed chosen $B$, let $\widetilde{\mathcal W}$ be the symmetrized right side of~\eqref{eq:energy-identity} with these filters and either the true $D_0$ or a certified upper matrix $\overline D_0$. If an additional matrix uncertainty has norm at most $\eta_D$, then
\begin{equation}\label{eq:grid-inflation}
 \lambda_{\max}(\mathcal W_s^B)
 \le\lambda_{\max}(\widetilde{\mathcal W})+\eta,
 \qquad \eta=(s+b)[(s+b)d_C+2d_R]+\eta_D.
\end{equation}
For an exact certified upper matrix, $\eta_D=0$. The nonnegative upper value on the right, divided by $s$ and square-rooted, replaces $y$ in Theorem~\ref{thm:filtered-bound}. Under consistent certified inputs it cannot be negative; negativity beyond rounding signals an inconsistent contract. Clipping an indefinite noisy estimate to the positive cone without the inflation in~\eqref{eq:grid-inflation} is not a certificate. Neither finite-field bias nor uncertainty in whitening is silently absorbed by these deterministic bounds. They require their own justified error allowances.

\subsection{Positive spectral measures give linear-energy control}
For reversible scalar normalized data, the centered spectral measure $\mu$ is a finite positive measure on positive decay rates. It has mass one and first moment $\beta=D_0$. The spectral theorem gives the first two formulas in
\begin{equation}
 C(t)=\int e^{-rt}\,d\mu(r),\qquad
 R(t)=\int re^{-rt}\,d\mu(r),\qquad
 \mathcal W_s=\int\frac{(r-\beta)^2}{s+r}\,d\mu(r).
\end{equation}
Polynomial division using $\int r\,d\mu=\beta$ proves~\eqref{eq:rev-energy}, while Jensen gives $C(t)\ge e^{-\beta t}$.

Let $k(t)=te^{-\beta t}$. The exact divided-difference identity is
\begin{equation}\label{eq:taylor-convolution}
 e^{-rt}-e^{-\beta t}+(r-\beta)te^{-\beta t}
 =(r-\beta)^2\int_0^t k(t-u)e^{-ru}\,du,
\end{equation}
with the continuous interpretation at $r=\beta$. Integrating against $\mu$ cancels the linear term. For any nonnegative kernel $k$,
\begin{equation}
 (s+r)(k*e^{-r\cdot})(t)\le s\norm k_1+\norm k_\infty.
\end{equation}
Here $\norm k_1=\beta^{-2}$ and $\norm k_\infty=(e\beta)^{-1}$, giving~\eqref{eq:rev-C}. Differentiating~\eqref{eq:taylor-convolution} introduces no endpoint term since $k(0)=0$. The absolute-value version of the preceding estimate uses
\begin{equation}
 \norm{k'}_1=\frac{2}{e\beta},\qquad \norm{k'}_\infty=1.
\end{equation}
Since $R=-C'$, this gives~\eqref{eq:rev-R}. Vanishing energy therefore implies uniform convergence of both complete curves. Conversely uniform correlation convergence implies convergence of its Laplace filter and hence vanishing energy by~\eqref{eq:rev-energy}. Uniform response convergence does the same, because $\Rhat=1-s\Chat$. These implications are at fixed $s,\beta>0$ and require no upper spectral rate.

\subsection{Sharp orders in finite-state families}
Take two independent symmetric telegraph coordinates with decays $\beta-\epsilon$ and $\beta+\epsilon$, $0<\epsilon<\beta$, and observe $(x+y)/\sqrt2$. This four-state reversible model has a fixed three-symbol law, unit variance, first energy $\beta$, and
\begin{equation}
 C_\epsilon(t)=e^{-\beta t}\cosh(\epsilon t),\qquad
 \mathcal W_s=\frac{\epsilon^2(s+\beta)}{(s+\beta)^2-\epsilon^2}.
\end{equation}
At every fixed $t>0$ its correlation error has a nonzero order-$\epsilon^2$ coefficient. Its response error does also, for example at $t=1/\beta$. Thus a uniform $o(\mathcal W_s)$ bound is impossible even in this class. In contrast, for the nonreversible three-state family~\eqref{eq:three-state-rates} with $B=-1$, direct inversion of its invariant block gives
\begin{equation}\label{eq:three-weak}
 \mathcal W_s=\frac{u^2(s+1)}{12[(s+1)^2-u/12]}.
\end{equation}
Its positive-time correlation error is of order $u$, and hence of order $\sqrt{\mathcal W_s}$. The reversible linear bound cannot be extended to arbitrary nonreversible systems under the same observation assumptions. Neither example determines the optimal numerical prefactors of the general bounds.

\subsection{The rare-fast energy and a sampled two-state certificate}
For the normalized family~\eqref{eq:rare-decay}, use $s=1$, $B=-1$, and invert the two-dimensional odd-sector resolvent. The result is
\begin{equation}\label{eq:rare-W-explicit}
 \mathcal W_n=4\widehat C_n(1)-2
 =\frac{2(n-1)^4(n+1)^2(n^2+n+1)^2}
 {2n^{11}+n^{10}+4n^9+2n^8-7n^6-4n^5-n^4+4n^3+2n^2-1}.
\end{equation}
Its numerator and denominator are positive for $n\ge4$, and $n\mathcal W_n\to1$ by comparing leading coefficients. The inequality $\mathcal W_n\le1/n$ can be checked without a limiting argument: after writing $1/n-\mathcal W_n$ as one rational function and substituting $n=m+4$, both numerator and denominator have nonnegative coefficients and positive constant terms. The supplied exact checker records every coefficient and verifies this polynomial certificate. Thus the estimate is for every $n\ge4$, not only the plotted points.

At lag $\tau$, symmetry of the fixed two-symbol law makes the endpoint-pair generator a telegraph generator of decay
\begin{equation}
 \beta_G=\frac{1-C_n(\tau)}{\tau}.
\end{equation}
For $\tau_n=n^{-1/2}$, the error estimate~\eqref{eq:rare-uniform} divided by $\tau_n$ tends to zero. Since $(1-e^{-\tau_n})/\tau_n\to1$, it follows that $\beta_G\to1$. The model's filtered energy relative to the common reference $B=-1$ is
\begin{equation}
 \mathcal W_1^{B=-1}(G_{\tau_n})=\frac{(\beta_G-1)^2}{1+\beta_G}\longrightarrow0.
\end{equation}
Use the general two-model estimate, not the fixed-first-moment reversible estimate, because $\beta_G$ need not equal one. At $n=10^4$, the exact-formula evaluation gives $\Gamma_n=9998.00010001\ldots$, $\mathcal W_n=0.00009999499624998759\ldots$, and $\beta_G=0.9949176301\ldots$. With $K_\infty=3$, the conservative all-time two-model correlation bound is $0.04079431\ldots$; the unit-bin response bound is $0.08158862\ldots$. The microscopic fast time is of order $n^{-2}$, much shorter than $\tau_n$. This passing example certifies an observed model without resolving the fast events, but both entropy productions are zero.

\bibliographystyle{unsrtnat}
\bibliography{references}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}